\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Knit degrees of finite monogenic inverse semigroups},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\M}{M(k,n)}

\title{Knit degrees of finite monogenic inverse semigroups}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 3, 1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
The knit degree of a finite non-commutative semigroup is the length of a shortest left path in its commuting graph. Ramirez showed that a finite inverse semigroup with a left path has knit degree $1$ or $2$, and gave an example of order $16$ and knit degree $2$, which answers a question of Paulista; that preprint also contains the knit degrees of the finite monogenic inverse semigroups of index at least $3$. We give a uniform treatment of all finite monogenic inverse semigroups in one walk model and determine the knit degree of every finite monogenic inverse semigroup: with index $k\ge2$ and period $n$, it has no left path if $k=2$, knit degree $2$ if $k=3$ and $n\ge3$, and knit degree $1$ otherwise. The classification and the example are formally verified in Lean~4 for the concrete walk model.
\end{abstract}

\section{Introduction}
Let $S$ be a finite non-commutative semigroup with centre $Z(S)$. The \emph{commuting graph} of $S$ has vertex set $S\setminus Z(S)$, two distinct vertices being adjacent if they commute. A \emph{left path} is a path $x_1-x_2-\dots-x_m$ in this graph with $x_1\ne x_m$ and $x_1x_i=x_mx_i$ for all $i$; the \emph{knit degree} of $S$ is the length $m-1$ of a shortest left path, if there is one. These notions were introduced by Ara\'ujo, Kinyon and Konieczny~\cite{akk}, who constructed bands of every knit degree $n\ge2$, $n\ne3$; Bauer and Greenfeld~\cite{bg} found a semigroup of knit degree~$3$. For inverse semigroups, Paulista~\cite{paulista} showed that Clifford semigroups have no left paths and that the symmetric inverse semigroup on at least three points has knit degree~$1$, and asked whether a finite non-commutative inverse semigroup can have knit degree greater than~$1$ \cite[Problem~7.2]{paulista}.

This question was answered by Ramirez~\cite{ramirez} in September 2026: every defined knit degree of a finite inverse semigroup is $1$ or $2$, and there is an example of order $16$ and degree $2$, which is of smallest possible order and unique up to isomorphism; these results are reported as verified in Lean. Version~1 of this note presented the answer to Problem~7.2 as new, which was wrong.

The preprint~\cite{ramirez} also proves most of Theorem~\ref{main}: its Lemmas~4 and~5 with Proposition~2 give the full classification in index $3$ (knit degree $1$ for periods $1$ and $2$, knit degree $2$ for every period at least $3$), and its Lemma~3 gives knit degree $1$ for every index at least $4$. No priority is claimed here for these values. What this note adds is a uniform proof through a single walk model that treats all indices $k\ge2$ and all periods, including the absence of left paths in index $2$, and a Lean formalization of the classification for all periods. We could access only the abstract of~\cite{ramirez}; the lemma and proposition numbers above were reported to us during moderation.

\section{The semigroups}
We use the description of the free monogenic inverse semigroup by walks on $\Z$. Its elements are the triples $(l,h,s)$ of integers with $l\le 0\le h$, $l\le s\le h$ and $l<h$ (the range $[l,h]$ and the end point $s$ of a walk starting at $0$), multiplied by
\[ (l,h,s)(l',h',s')=\bigl(\min(l,s+l'),\ \max(h,s+h'),\ s+s'\bigr). \]
The \emph{width} of $(l,h,s)$ is $h-l$; the width of a product is at least the width of each factor. For $k,n\ge1$ let $\M$ consist of the triples of width less than $k$ together with the cyclic group $\Z_n$. A product of two triples is the triple above if its width is less than $k$, and $s+s'\bmod n$ otherwise; the product of $(l,h,s)$ and $g\in\Z_n$, in either order, is $s+g$; and $\Z_n$ is multiplied by addition. This $\M$ is the finite monogenic inverse semigroup of index $k$ and period $n$ (see~\cite{preston}), with $(l,h,s)^{-1}=(l-s,h-s,-s)$; for $k\ge2$ it is generated by $a=(0,1,1)$ and $a^{-1}=(-1,0,-1)$, and $M(1,n)=\Z_n$ is a cyclic group.

The map $\deg\colon\M\to\Z_n$ with $\deg(l,h,s)=s\bmod n$ and $\deg g=g$ is a homomorphism. Every $g\in\Z_n$ is central, because $gu=g+\deg u=ug$. Hence all vertices of the commuting graph are triples.

\begin{theorem}\label{main}
Let $k\ge2$ and $n\ge1$.
\begin{enumerate}
\item If $k=2$, then $\M$ has no left path.
\item If $k=3$ and $n\ge3$, then the knit degree of $\M$ is $2$.
\item If $k\ge4$, or $k=3$ and $n\le2$, then the knit degree of $\M$ is $1$.
\end{enumerate}
\end{theorem}

Parts (2) and (3) are due to Ramirez~\cite{ramirez}: Lemmas~4 and~5 with Proposition~2 there give the classification in index $3$, and Lemma~3 there gives knit degree $1$ for every index at least $4$. The proof below is a uniform one in the walk model.

\begin{corollary}
$M(3,3)$ has $16$ elements and knit degree $2$.
\end{corollary}
\begin{proof}
There are $13$ triples of width at most $2$, and $\Z_3$ has $3$ elements. Apply Theorem~\ref{main}(2).
\end{proof}
This recovers the answer of~\cite{ramirez} to \cite[Problem~7.2]{paulista}.

\section{Proof of Theorem~\ref{main}}
The end points $x=x_1$, $y=x_m$ of a left path are distinct vertices with
\begin{equation}\label{ends}
x^2=yx,\qquad xy=y^2 .
\end{equation}
Applying $\deg$ to $x^2=yx$ gives $\deg x=\deg y$. A left path of length $1$ is a pair of distinct vertices with $x^2=xy=yx=y^2$.

\subsection*{Index two}
The triples are $e=(0,1,0)$, $f=(-1,0,0)$, $a$ and $a^{-1}$. Condition~\eqref{ends} is symmetric in $x$ and $y$, and it fails for each of the six pairs: $fe\in\Z_n$ but $e^2=e$; $a^{-1}a=f$ but $a^2\in\Z_n$; $ae\in\Z_n$ but $e^2=e$; $a^{-1}e=a^{-1}\ne e$; $af=a\ne f$; and $a^{-1}f\in\Z_n$ but $f^2=f$.

\subsection*{Index three, period at least three}
Put $b=a^2a^{-1}=(0,2,1)$, and note $a^2=(0,2,2)$. A direct computation gives
\[ a^2=ba=(0,2,2),\qquad ab=b^2=2,\qquad a\cdot a^2=a^2\cdot a=b\cdot a^2=a^2\cdot b=3, \]
where $2,3\in\Z_n$. So $a-a^2-b$ is a path with $a x=bx$ for $x\in\{a,a^2,b\}$. All three are non-central: $aa^{-1}=(0,1,0)\ne(-1,0,0)=a^{-1}a$; $a^2a^{-1}=b\ne(-1,1,1)=a^{-1}a^2$; and $ba=a^2\ne ab$. Hence there is a left path of length $2$.

Suppose that $x=(l,h,s)$ and $y=(l',h',s')$ are distinct with $x^2=xy=yx=y^2$. Here $x^2$ is a triple exactly if $h-l+|s|\le2$. Since $s\equiv s'\pmod n$, $n\ge3$ and $|s|,|s'|\le2$, we are in one of the following cases.
\begin{itemize}
\item $s=s'=0$: then $x,y$ are idempotents, so $x=x^2=y^2=y$.
\item $|s|=|s'|=2$ and $s=s'$: there is only one triple of width at most $2$ for each of $s=2$ and $s=-2$, so $x=y$.
\item $\{s,s'\}=\{2,-2\}$ ($n=4$): with $x=a^2$ and $y=a^{-2}$ we get $xy=(0,2,0)$, a triple, while $x^2\in\Z_n$.
\item $s=s'=1$: the triples are $a=(0,1,1)$, $(0,2,1)$ and $(-1,1,1)$. Only the square of $a$ is a triple, so $x^2=y^2$ and $x\ne y$ force $\{x,y\}=\{(0,2,1),(-1,1,1)\}$. But $(0,2,1)(-1,1,1)=(0,2,2)$ is a triple, while $x^2\in\Z_n$.
\item $s=1$, $s'=-2$ ($n=3$): $y=(-2,0,-2)$ and $y^2\in\Z_n$, so $x\in\{(0,2,1),(-1,1,1)\}$. If $x=(0,2,1)$ then $yx=(-2,0,-1)$ is a triple, and if $x=(-1,1,1)$ then $xy=(-1,1,-1)$ is a triple; both contradict $x^2\in\Z_n$.
\end{itemize}
The cases $s=s'=-1$ and $\{s,s'\}=\{-1,2\}$ follow by replacing $x,y$ with $x^{-1},y^{-1}$, which preserves the assumption. Hence there is no left path of length $1$.

\subsection*{The remaining cases}
It suffices to give distinct vertices $x,y$ with $x^2=xy=yx=y^2$.

For $k\ge4$ take $x=(0,k-1,1)$ and $y=(-2,k-3,1)$. The products $x^2,xy,yx,y^2$ have widths $k,k,k+2,k$, so all equal $2\in\Z_n$. Moreover $x$ is non-central, since $ax\in\Z_n$ and $xa=(0,k-1,2)$; and $y$ is non-central, since $ya^{-1}=(-2,k-3,0)$ and $a^{-1}y=(-3,k-4,0)$.

For $k=3$ and $n\le2$ take $x=(0,2,1)$ and $y=(-2,0,-1)$. All four products lie in $\Z_n$, with values $2,0,0,-2$, and these are equal modulo $n$. Moreover $xa=(0,2,2)$ while $ax\in\Z_n$, and $ya^{-1}=(-2,0,-2)$ while $a^{-1}y\in\Z_n$. This completes the proof.\qed

\section{Formal verification}
The classification and the example are formally verified for the concrete walk model in Lean~4 (v4.36.0) with Mathlib v4.36.0, in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{3b0110e643c0c10184048d64647215a57df8fff2}
\end{center}
in the file \path{Proofs/KnitDegree.lean}. There $\M$ is \texttt{KnitMono.M k n} and all names have the prefix \path{KnitMono}; Theorem~\ref{main} is \path{no_leftPath}, \path{knitDegree_three} and \path{knitDegree_one}; the corollary, including the number of elements and uniqueness of inverses, is \path{exists_inverse_semigroup_knitDegree_two}; and \path{existsUnique_inverse} and \path{closure_generator} show that $\M$ is an inverse semigroup generated by $a$ and $a^{-1}$ (the latter for $k\ge2$). The identification with the abstract monogenic inverse semigroup of index $k$ and period $n$ is not formalized. The command \texttt{lake build} \path{Proofs.Check.KnitDegree} prints the axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude and other models) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}